\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Simple interpolation in polydisc Hardy spaces},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Hardy spaces, interpolation, polydisc, Carleson measures}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Simple interpolation in the polydisc]{Simple interpolation in polydisc Hardy spaces}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf1}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\M}{M_{\mathrm{str}}}

\begin{document}
\begin{abstract}
We resolve Chalmoukis and Dayan's question for \(2<p<4\): simple interpolation in \(H^p(\D^d)\) implies universal interpolation. For every finite \(p>2\) and fixed dimension, the associated atomic measure satisfies the open-set product Carleson condition, giving embeddings for all analytic \(H^s\), \(s>0\), and separately harmonic \(h^s\), \(s>1\).
\end{abstract}
\maketitle

\section{Introduction and main results}
Let \(\D\) be the unit disc and let \(\T=\R/\Z\) carry normalized Lebesgue measure. All product boundary measures are denoted by \(m\). For \(s>0\), the analytic Hardy space on \(\D^d\) has norm or quasi-norm
\[
 \|f\|_{H^s}^s=\sup_{0<r<1}\int_{\T^d}|f(r\zeta)|^s\,dm(\zeta).
\]
The space \(h^s(\D^d)\) consists of functions harmonic in each complex coordinate separately, with the same radial \(L^s\) norm. For a finite or countable sequence of distinct points \(\Lambda=(z_i)\subset\D^d\), write
\[
 a_i=\prod_{j=1}^d(1-|z_i^j|^2),\qquad
 T^s_\Lambda f=(a_i^{1/s}f(z_i))_i,
 \qquad \mu_\Lambda=\sum_i a_i\delta_{z_i}.
\]
The sequence is \emph{simply interpolating} for \(H^s\) if
\(T^s_\Lambda(H^s)\supseteq\ell^s\). This definition does not require that every \(H^s\) function have an \(\ell^s\) trace. It is \emph{universally interpolating} if the trace maps boundedly into \(\ell^s\) and is onto.

Chalmoukis and Dayan \cite[Theorem~1.1]{CD} proved that the implication from simple to universal interpolation fails for \(1\le p\le2\) in dimension at least two. Amar's theorem \cite{Amar} gives the Carleson estimate at the exponent \(r\) defined by \(1/p+1/r=1/2\) whenever \(p>2\). For \(p\ge4\) one has \(r\le p\), and the upward monotonicity of analytic Carleson embeddings \cite[Lemma~3.4]{CD} yields universal interpolation, as in \cite[Corollary~1.3]{CD}. They left \(2<p<4\) open, and we complete this interval. Our argument gives the stronger open-set product Carleson condition.

For a proper arc \(I\subset\T\) of length \(0<|I|<1\), set
\[
 S(I)=\{re^{2\pi i\theta}:\theta\in I,\ 0<r<1,\ 1-r\le |I|\}.
\]
We also allow the entire circle as an arc, with \(S(\T)=\D\). Thus zero belongs precisely to the full-circle tent, and no angle at zero is required. For a product rectangle \(Q=I_1\times\cdots\times I_d\), put \(S(Q)=\prod_jS(I_j)\). For an open \(U\subset\T^d\), set
\(S(U)=\bigcup_{Q\subset U}S(Q)\). In particular \(S(\T^d)=\D^d\), including every node with a zero coordinate.

\begin{theorem}\label{thm:main}
Fix \(d\ge1\) and \(2<p<\infty\). If \(\Lambda\) is simply interpolating for \(H^p(\D^d)\), then there is \(C_0<\infty\) such that
\begin{equation}\label{eq:openset}
 \mu_\Lambda(S(U))\le C_0m(U)
 \qquad\text{for every open }U\subset\T^d.
\end{equation}
For every \(s>0\),
\begin{equation}\label{eq:analytic}
 \sum_i a_i|f(z_i)|^s\le C_s\|f\|_{H^s}^s
 \qquad(f\in H^s(\D^d)).
\end{equation}
For every \(1<s<\infty\), the corresponding estimate holds for the separately harmonic Hardy space \(h^s(\D^d)\). In particular, \(\Lambda\) is universally interpolating for \(H^p\).
\end{theorem}
The constants depend on \(d,p\) and the simple interpolation constant, and in the harmonic assertion also on \(s\). There is no assumption of product structure, reflection symmetry or uniform kernel norms. No bounded linear right inverse is asserted.

The key point is a strict subquadratic exponent in the dual space: \(q=p'\in(1,2)\). Random signs turn lower synthesis bounds into a lower bound for the integral of the maximum of normalized kernel amplitudes. Integrable tails then force packing of actual boundary rectangles. This yields an open-set condition, rather than only a one-rectangle test. The final embeddings follow directly from the product Poisson kernel and strong maximal estimates. We do not use an equivalence between analytic and separately harmonic Carleson measures. Limani, Perfekt and Rydhe \cite[Theorem~1.1]{LPR} exhibit an \(H^2\)-Carleson measure on the bidisc that is neither an \(H^1\)- nor an \(h^2\)-Carleson measure. Their counterexample concerns general positive measures, not the simple interpolation hypothesis used here; our open-set packing is proved directly from that hypothesis.

\section{A lower synthesis estimate from simple interpolation}
For \(z_i\in\D^d\), let
\[
 K_i(\zeta)=\prod_{j=1}^d(1-\overline{z_i^j}\zeta_j)^{-1}
\]
be its Szeg\H{o} kernel. The reproducing formula is
\begin{equation}\label{eq:reproduce}
 f(z_i)=\int_{\T^d}f^*(\zeta)\overline{K_i(\zeta)}\,dm(\zeta),
 \qquad f\in H^p.
\end{equation}
It follows from the iterated Cauchy formula for polynomials and passage in \(H^p\); each fixed kernel is bounded on the boundary. In particular, every fixed evaluation is continuous.

\begin{lemma}\label{lem:dual}
If \(\Lambda\) is simply interpolating for \(H^p\), \(1<p<\infty\), there is \(C<\infty\) such that every \(b\in\ell^p\) has an interpolant with \(\|f\|_{H^p}\le C\|b\|_{\ell^p}\). For \(q=p'\), every finite index set \(J\) and every complex coefficient family \(c\),
\begin{equation}\label{eq:dual}
 \left\|\sum_{i\in J}c_i a_i^{1/p}K_i\right\|_{L^q}
 \ge C^{-1}\|c\|_{\ell^q}.
\end{equation}
\end{lemma}
\begin{proof}
Give the graph domain
\[
 X=\{f\in H^p:T^p_\Lambda f\in\ell^p\}
\]
the norm \(\|f\|_X=\|f\|_{H^p}+\|T^p_\Lambda f\|_{\ell^p}\). It is complete. Indeed, an \(X\)-Cauchy sequence converges to \(f\) in \(H^p\) and its traces converge to some \(b\in\ell^p\). Continuity of each evaluation identifies \(b_i=a_i^{1/p}f(z_i)\). Thus the limit lies in \(X\), with convergence in its norm. The map \(T^p_\Lambda:X\to\ell^p\) is a bounded surjection. The open mapping theorem supplies \(C\), without assuming that the trace is bounded on all of \(H^p\).

For nonzero \(c\), put
\[
 b_i=\frac{c_i|c_i|^{q-2}}{\|c\|_q^{q-1}}\quad(c_i\ne0),
 \qquad b_i=0\quad(c_i=0),
\]
with support on \(J\). Since \(p(q-1)=q\),
\[
 \sum_i|b_i|^p=\frac{\sum_i|c_i|^q}{\|c\|_q^q}=1,\qquad
 \sum_i b_i\overline{c_i}=\frac{\sum_i|c_i|^q}{\|c\|_q^{q-1}}=\|c\|_q.
\] Interpolate these data, with zero values prescribed at the remaining indices, at cost at most \(C\). Formula \eqref{eq:reproduce} and H\"older give
\[
 \|c\|_q
 =\sum_{i\in J}\overline{c_i}a_i^{1/p}
       \int f^*\overline{K_i}\,dm
 =\int f^*\overline{\sum_{i\in J}c_i a_i^{1/p}K_i}\,dm
 \le C\left\|\sum_{i\in J}c_i a_i^{1/p}K_i\right\|_q.
\]
The zero coefficient vector is immediate.
\end{proof}

\section{Random signs and localization}
We isolate the measure-theoretic estimate used in both applications.
\begin{lemma}\label{lem:localize}
Let \((X,m)\) be a measure space, let \(a_i>0\), and let \(v_i\) be complex measurable functions. Suppose \(1<q<2\), and for every finite index set \(J\),
\begin{equation}\label{eq:signlower}
 \E_\epsilon\left\|\sum_{i\in J}\epsilon_i v_i\right\|_q^q
 \ge c\sum_{i\in J}a_i,
\end{equation}
where the signs are independent and uniform in \(\{-1,1\}\). Put \(u_i=|v_i|^q\), and suppose
\[
 \int u_i\,dm\le A_0a_i,\qquad u_i\le M_0,\qquad
 \int_{X\setminus R_i}u_i\,dm\le\delta a_i.
\]
Set \(\beta=1-q/2>0\) and \(\eta=(cA_0^{-q/2})^{1/\beta}\). If \(\delta<\eta\), then
\begin{equation}\label{eq:packinggeneral}
 \sum_{i\in J}a_i\le\frac{M_0}{\eta-\delta}
          m\!\left(\bigcup_{i\in J}R_i\right)
 \qquad\text{for every finite }J.
\end{equation}
\end{lemma}
\begin{proof}
Write \(A=\sum_{i\in J}a_i\), \(W=\sum_{i\in J}u_i\), and \(M=\max_{i\in J}u_i\). Concavity of \(x^{q/2}\) and the exact second sign moment imply
\[
 \E_\epsilon\left|\sum_i\epsilon_iv_i\right|^q
 \le\left(\E_\epsilon\left|\sum_i\epsilon_iv_i\right|^2\right)^{q/2}
 =\left(\sum_i u_i^{2/q}\right)^{q/2}
 \le M^{1-q/2}W^{q/2}.
\]
The last inequality follows from \(u_i^{2/q}\le M^{2/q-1}u_i\). Integrating and applying H\"older gives
\[
 cA\le\left(\int M\,dm\right)^\beta
           \left(\int W\,dm\right)^{q/2}
 \le\left(\int M\,dm\right)^\beta(A_0A)^{q/2}.
\]
Thus \(\int M\,dm\ge\eta A\). On \(\mathcal R=\bigcup_iR_i\), the maximum is at most \(M_0\); outside it, bound by the sum of the individual tails. Hence
\[
 \eta A\le M_0m(\mathcal R)+\delta A,
\]
which proves the assertion.
\end{proof}

For the Hardy problem take \(v_i=a_iK_i\). In \eqref{eq:dual}, choose \(c_i=\epsilon_i a_i^{1/q}\), which are real coefficients, so conjugation acts only on the kernels in the reproducing pairing. Since \(1/p+1/q=1\), for every sign vector,
\begin{equation}\label{eq:hardysigns}
 \left\|\sum_{i\in J}\epsilon_i a_iK_i\right\|_q^q
 \ge C^{-q}\sum_{i\in J}a_i.
\end{equation}
This proves \eqref{eq:signlower} with \(c=C^{-q}\).

\subsection{Actual kernel tails}
Write \(z=re^{2\pi i\theta}\), \(h=1-r\), and
\(x=\operatorname{dist}_{\T}(\zeta,\theta)\in[0,1/2]\). When \(r=0\), choose any \(\theta\). The identity
\[
 |1-re^{2\pi ix}|^2=h^2+4r\sin^2(\pi x)
\]
gives \(|1-re^{2\pi ix}|\ge(h+x)/2\). For \(r\ge1/2\), use \(\sin(\pi x)\ge2x\); for \(r<1/2\), use \(h>1/2\ge x\) and the lower bound \(h\). Since \(h\le1-r^2\le2h\),
\[
 \frac{1-r^2}{|1-\bar z\zeta|}\le2,
 \qquad
 \left|\frac{1-r^2}{1-\bar z\zeta}\right|^q
 \le4^q\left(\frac h{h+x}\right)^q.
\]
Let \(I_z^L\) be the arc of radius \(Lh\) about \(\theta\), saturated at \(\T\), with \(L\ge1\). For \(C_q=2\cdot4^q/(q-1)\), direct integration yields
\begin{align}
 \int_\T\left|\frac{1-r^2}{1-\bar z\zeta}\right|^qdm
 &\le C_q(1-r^2),\label{eq:oneint}\\
 \int_{\T\setminus I_z^L}\left|\frac{1-r^2}{1-\bar z\zeta}\right|^qdm
 &\le C_q(1-r^2)(1+L)^{1-q}.\label{eq:onetail}
\end{align}
For example, the second integral is at most
\(2\cdot4^q h\int_L^\infty(1+t)^{-q}\,dt\); when the arc is full the integral is zero.

Set \(R_i^L=\prod_{j=1}^dI_{z_i^j}^L\). Products of \eqref{eq:oneint}, together with the coordinate union bound for the complement, give
\[
 u_i\le2^{dq},\qquad \int u_i\,dm\le C_q^d a_i,
 \qquad \int_{(R_i^L)^c}u_i\,dm
       \le dC_q^d(1+L)^{1-q}a_i.
\]
In Lemma~\ref{lem:localize}, choose \(A_0=C_q^d\) and then fix \(L\) large enough that
\(dC_q^d(1+L)^{1-q}\le\eta/2\). This is possible precisely because \(q>1\). We obtain
\begin{equation}\label{eq:packing}
 \sum_{i\in J}a_i\le B\,m\!\left(\bigcup_{i\in J}R_i^L\right),
 \qquad B=\frac{2^{dq+1}}\eta,
\end{equation}
for every finite \(J\). In particular, \(\sum_i a_i\le B\).

\section{Open-set packing and all-exponent embeddings}
Let \(\M\) denote the uncentered strong maximal function on \(\T^d\), over products of arcs. If \(M_j\) is the ordinary uncentered maximal operator in coordinate \(j\), then
\[
 \M F\le M_1\cdots M_d F,
 \qquad \|\M F\|_{L^r}\le C_{d,r}\|F\|_{L^r},\quad1<r<\infty.
\]
For any rectangle $I_1\times\cdots\times I_d$ containing $\zeta$, its average is an iterated integral. Starting in the innermost coordinate, the corresponding average is at most the one-variable uncentered maximal function at that coordinate of $\zeta$. Repeat inside the remaining integrals to bound the rectangle average by $M_1\cdots M_dF(\zeta)$, and take the supremum. For the norm estimate, if $C_r$ is the one-dimensional bound, Fubini applied to fixed other coordinates yields $\|M_jF\|_r^r\le C_r^r\|F\|_r^r$ for each $j$. Iterating gives $\|M_1\cdots M_dF\|_r\le C_r^d\|F\|_r$.

\subsection{Tents over arbitrary open sets}
Fix open \(U\) and a finite set of nodes \(z_i\in S(U)\). Choose rectangles \(Q_i=\prod_jI_j\subset U\) with \(z_i\in S(Q_i)\). If \(z_i^j=0\), then \(I_j=\T\) by definition and the corresponding receiving arc \(I_{z_i^j}^L=\T\); keep that coordinate unchanged. Otherwise, for \(\zeta\in R_i^L\), enlarge \(I_j\) by at most \(L(1-|z_i^j|)\) on each side so that it contains \(\zeta_j\). The enlarged arc, saturated if necessary, has length at most \((1+2L)|I_j|\), because \(1-|z_i^j|\le|I_j|\). This length estimate includes the full-circle case. The resulting rectangle \(Q'_i\) contains both \(\zeta\) and \(Q_i\). Thus
\[
 \M\one_U(\zeta)\ge\frac{m(Q_i)}{m(Q'_i)}\ge(1+2L)^{-d}.
\]
The finite union is contained in the level set $\{\M\one_U\ge(1+2L)^{-d}\}$. Applying Chebyshev's inequality with exponent two gives
\[
 m\!\left(\bigcup_i R_i^L\right)
 \le (1+2L)^{2d}\|\M\one_U\|_2^2
 \le C_{d,2}^2(1+2L)^{2d}m(U).
\]
Combine with \eqref{eq:packing} and exhaust the nodes in \(S(U)\). This proves \eqref{eq:openset}, the open-set product condition of Chang \cite{Chang}. The centered rectangles themselves need not lie in \(U\).

\subsection{Poisson domination on each receiving rectangle}
The one-coordinate Poisson kernel obeys
\[
 P_z(\xi)=\frac{1-r^2}{|1-re^{2\pi ix}|^2}
 \le\frac{8h}{(h+x)^2}.
\]
Let \(J_k\) be the arc about \(\theta\) of radius \(2^kh\), saturated at the circle. Taking \(k=0\) when \(x\le h\), and otherwise the first \(k\) with \(x\le2^kh\), gives
\begin{equation}\label{eq:dyadicpoisson}
 P_z\le64\sum_{k\ge0}2^{-k}|J_k|^{-1}\one_{J_k}.
\end{equation}
Indeed, for \(k\ge1\) use \(x>2^{k-1}h\) and \(|J_k|\le2^{k+1}h\); the same displayed constant covers \(k=0\).

For \(\zeta\in R_i^L\), enlarge the radius of every arc in the product expansion of \eqref{eq:dyadicpoisson} from \(2^kh\) to \(\max\{L,2^k\}h\). Its length increases by at most \(L\), and the enlarged arc contains \(\zeta_j\). Each product average is bounded by \(L^d\M F(\zeta)\). Summing the geometric coefficients gives, for every nonnegative \(F\),
\begin{equation}\label{eq:poissonmax}
 P[F](z_i)\le(128L)^d\M F(\zeta)
 \qquad(\zeta\in R_i^L),
\end{equation}
where \(P\) is the product Poisson extension. For a coordinate \(z_i^j=0\), its height is \(h_j=1\), so \(I_{z_i^j}^{L}=\T\) and every dyadic arc \(J_k=\T\) is saturated. In this coordinate \(P_0\equiv1\); the product-average bound in \eqref{eq:poissonmax} therefore holds for every point of the full receiving arc without any choice of angle. The packing inequality \eqref{eq:packing} already applies to every finite family of nodes, so the analytic and harmonic layer-cake arguments below include all such coordinates with exactly the same constants.

\subsection{Analytic spaces}
Fix \(s>0\), \(f\in H^s\), and \(0<\rho<1\). Put \(f_\rho(z)=f(\rho z)\) and \(F_\rho(\xi)=|f_\rho(\xi)|^{s/2}\). Separate subharmonicity and successive one-variable Poisson majorants imply
\[
 |f_\rho(z)|^{s/2}\le P[F_\rho](z),
 \qquad \|F_\rho\|_2^2\le\|f\|_{H^s}^s.
\]
All integrands are nonnegative, so the successive integrations are justified by Tonelli. Let \(J\) be any finite node family and put
\(J_t=\{i\in J:|f_\rho(z_i)|^{s/2}>t\}\). By \eqref{eq:poissonmax},
\[
 \bigcup_{i\in J_t}R_i^L
 \subset\{\M F_\rho>t/(128L)^d\}.
\]
Use \eqref{eq:packing}, multiply by \(2t\), and integrate over \(t>0\). The layer-cake identity yields
\begin{align*}
 \sum_{i\in J}a_i|f_\rho(z_i)|^s
 &=\int_0^\infty2t\sum_{i\in J_t}a_i\,dt\\
 &\le B(128L)^{2d}\|\M F_\rho\|_2^2
 \le B(128L)^{2d}C_{d,2}^2\|f\|_{H^s}^s.
\end{align*}
First let \(\rho\uparrow1\) on the fixed finite set, using continuity at the interior nodes; then exhaust the sequence. This proves \eqref{eq:analytic} for all \(s>0\), including subunit exponents.

\subsection{Separately harmonic spaces and universal interpolation}
For \(u\in h^s\), \(1<s<\infty\), the product Poisson identity and the triangle inequality give
\( |u_\rho(z)|\le P[|u_\rho|](z)\).
Apply \eqref{eq:poissonmax} to \(F_\rho=|u_\rho|\), and use \eqref{eq:packing} on the nodes where \(|u_\rho(z_i)|>t\). Integration against \(st^{s-1}\) and the \(L^s\) maximal bound yield
\[
 \sum_i a_i|u(z_i)|^s
 \le B(128L)^{ds}C_{d,s}^s\|u\|_{h^s}^s,
\]
after the same radial and finite-family limits. At \(s=p\), \eqref{eq:analytic} reads
\[
 \|T^p_\Lambda f\|_{\ell^p}^p
       =\sum_i a_i|f(z_i)|^p\le C_p\|f\|_{H^p}^p.
\]
Taking the \(p\)-th root proves that \(T^p_\Lambda:H^p\to\ell^p\) is bounded on the whole Hardy space. Simple interpolation gives every element of \(\ell^p\) as a trace, including prescribed zero entries, so this bounded map is onto. This is universal interpolation, proving Theorem~\ref{thm:main}.

\section{Finite signed tests and the threshold}
The geometric conclusion needs less than interpolation of arbitrary infinite data.
\begin{proposition}\label{prop:signcost}
Fix \(2<p<\infty\). For finite nonempty \(J\), put \(A_J=\sum_{i\in J}a_i\) and
\[
 m_\epsilon=\inf\{\|f\|_{H^p}: f(z_i)=\epsilon_i\text{ for }i\in J\}.
\]
Each of the following hypotheses, with constants independent of \(J\), implies the open-set and embedding conclusions of Theorem~\ref{thm:main}:
\begin{enumerate}
\item at least a fixed fraction \(\tau>0\) of all signs have \(m_\epsilon\le C A_J^{1/p}\);
\item for some fixed \(t>0\), \(\E_\epsilon m_\epsilon^t\le C^t A_J^{t/p}\).
\end{enumerate}
These finite tests alone do not assert surjectivity of the infinite trace.
\end{proposition}
\begin{proof}
Finite polynomial interpolation at distinct nodes makes \(m_\epsilon\) finite; evaluation continuity makes it positive. Every interpolant satisfies
\[
 A_J=\sum_{i\in J}\epsilon_i a_i f(z_i)
     =\int f^*\sum_{i\in J}\epsilon_i a_i\overline{K_i}\,dm
 \le\|f\|_{H^p}\left\|\sum_{i\in J}\epsilon_i a_iK_i\right\|_q.
\]
Take the infimum. In case (1), averaging the \(q\)-th power gives \eqref{eq:signlower} with \(c=\tau C^{-q}\). In case (2), Jensen for \(x\mapsto x^{-q/t}\) gives
\[
 \E m_\epsilon^{-q}\ge(\E m_\epsilon^t)^{-q/t}
 \ge C^{-q}A_J^{-q/p}.
\]
Multiplication by \(A_J^q\), and \(q-q/p=1\), again gives \eqref{eq:signlower}. The preceding localization and maximal estimates apply unchanged.
\end{proof}

\begin{remark}[Subunit negative examples]
The counterexample of Chalmoukis and Dayan \cite[Theorem~1.1]{CD}, simply interpolating throughout \(1\le t\le2\) but not Carleson for any finite \(t\ge1\), also gives failure for \(0<p<1\) by an elementary power argument. Choose \(k=\lceil1/p\rceil\), so \(1\le kp\le2\). Given \(b\in\ell^p\), choose coordinatewise roots \(c_i^k=b_i\); then \(c\in\ell^{kp}\). Interpolate \(a_i^{1/(kp)}g(z_i)=c_i\) with \(g\in H^{kp}\). The function \(g^k\in H^p\) has normalized trace \(b\). If this sequence were \(H^p\)-Carleson, applying its estimate to \(g^k\) for every \(g\in H^{kp}\) would give an \(H^{kp}\)-Carleson estimate, a contradiction. The bidisc example embeds into every higher polydisc by appending zero coordinates. Thus, for each \(d\ge2\), the implication for all sequences at a fixed finite positive exponent holds exactly when \(p>2\). The negative construction belongs to \cite{CD}; only the power reduction is used here.
\end{remark}

At \(p=2\), the crucial exponent \(\beta=1-q/2\) vanishes. At \(p=\infty\), the dual value \(q=1\) loses the summable tail in \eqref{eq:onetail}. The proof makes no assertion at that endpoint. The one-dimensional situation is different: the classical simple-to-universal interpolation theorem already applies there, as recalled in \cite{CD}.

\section{An interior-area version for Bergman spaces}
Let \(A^s(\D^d)\) carry normalized product planar area \(dm_A=\prod_jdA(z_j)/\pi\). In this section replace the Hardy weights and kernels by
\[
 b_i=\prod_{j=1}^d(1-|z_i^j|^2)^2,
 \qquad \mathcal K_i(w)=\prod_{j=1}^d(1-\overline{z_i^j}w_j)^{-2}.
\]
The calligraphic symbol \(\mathcal K_i\) denotes the Bergman kernel throughout this section, distinct from the Hardy kernel \(K_i\). These are the actual Bergman reproducing kernels: in one variable,
\(\int_\D|w|^{2n}dm_A=1/(n+1)\), and summing \(\sum_{n\ge0}(n+1)t^n=(1-t)^{-2}\) gives the formula.

\begin{proposition}\label{prop:bergman}
Fix \(d\ge1\) and \(2<p<\infty\). If the normalized trace
\(f\mapsto(b_i^{1/p}f(z_i))_i\) is simply interpolating on \(A^p(\D^d)\), then \(\sum_i b_i\delta_{z_i}\) is an \(A^s\)-Carleson measure for every \(s>0\). The trace is universally interpolating at the original exponent \(p\).
\end{proposition}
This is an independent application of Lemma~\ref{lem:localize}, not an assertion of a new optimal characterization of Bergman interpolation.
\begin{proof}
The graph-domain and reproducing arguments of Lemma~\ref{lem:dual} apply in interior area and give, with \(q=p'\),
\[
 \left\|\sum_{i\in J}\epsilon_i b_i\mathcal K_i\right\|_{L^q(dm_A)}^q
 \ge C^{-q}\sum_{i\in J}b_i.
\]
The reproducing formula for \(A^p\) follows by polynomial approximation: radial dilations are contractions by monotonicity of radial means, converge in norm by a boundary-collar decomposition, and their Taylor polynomials converge uniformly on the closed polydisc. Fixed kernels are bounded there, so the pairing passes to the limit.

For one coordinate, put \(r=|z|\), \(h=1-r\), and \(x=|w-z|\). The identity
\[
 |1-\bar zw|^2=|w-z|^2+(1-|z|^2)(1-|w|^2)
\]
and \(|1-\bar zw|\ge h\) imply \(|1-\bar zw|\ge(h+x)/2\). Hence
\[
 \left|\frac{(1-r^2)^2}{(1-\bar zw)^2}\right|^q\le4^q,
 \qquad
 \left|\frac{(1-r^2)^2}{(1-\bar zw)^2}\right|^q
 \le16^q\left(\frac h{h+x}\right)^{2q}.
\]
Integrate in polar coordinates centered at \(z\), enlarging the domain to the plane. With \(D_q=2\cdot16^q/(2q-2)\), this gives
\begin{align*}
 \int_\D\left|\frac{(1-r^2)^2}{(1-\bar zw)^2}\right|^qdm_A(w)
 &\le D_q(1-r^2)^2,\\
 \int_{|w-z|>Lh}\left|\frac{(1-r^2)^2}{(1-\bar zw)^2}\right|^qdm_A(w)
 &\le D_q(1-r^2)^2(1+L)^{2-2q}.
\end{align*}
Indeed, the corresponding radial integral is bounded by
\(2\cdot16^q h^2\int t(1+t)^{-2q}dt\), and
\(t(1+t)^{-2q}\le(1+t)^{1-2q}\).

For \(R_i=\prod_j(B(z_i^j,L(1-|z_i^j|))\cap\D)\), products and the union bound verify the hypotheses of Lemma~\ref{lem:localize} with
\(A_0=D_q^d\), \(M_0=4^{dq}\), and
\(\delta=dD_q^d(1+L)^{2-2q}\). Fixing \(L\) sufficiently large yields
\begin{equation}\label{eq:bergpacking}
 \sum_{i\in J}b_i\le B_A m_A\!\left(\bigcup_{i\in J}R_i\right).
\end{equation}

To turn this into embeddings, extend \(F=|f|^{s/2}\) by zero outside \(\D^d\). Separate subharmonicity gives
\[
 |f(z_i)|^{s/2}\le\fint_{\prod_j B(z_i^j,h_j/2)}|f|^{s/2},
 \qquad h_j=1-|z_i^j|.
\]
For every \(w\in R_i\), the larger discs \(B(z_i^j,(L+1)h_j)\) contain both \(w_j\) and the submean discs. Their volume ratio is \((2(L+1))^{2d}\). Therefore
\[
 |f(z_i)|^{s/2}\le(2(L+1))^{2d}M_{\mathcal B}F(w),\quad w\in R_i,
\]
where \(M_{\mathcal B}\) is the maximal operator over products of planar discs in \((\R^2)^d\). Its \(L^2\) norm is bounded by composition of the ordinary coordinate planar maximal operators. Use \eqref{eq:bergpacking} on observation superlevel sets and integrate the squared layer cake. Since
\(\|F\|_2^2=\|f\|_{A^s}^s\), with the same normalized area convention on the ambient space, we obtain
\[
 \sum_{i\in J}b_i|f(z_i)|^s\le C_{p,d,C}\|f\|_{A^s}^s.
\]
Exhaust finite \(J\). Taking \(s=p\) supplies boundedness of the entire trace; the hypothesis supplies surjectivity.
\end{proof}
The proof uses the interior-area kernel, its area tails and planar maximal functions throughout; no boundary Hardy characterization is transferred to area measure.

\clearpage
\section*{Use of generative AI and author responsibility}
OpenAI ChatGPT was used in mathematical exploration, development of the proof, computational checks and preparation of this manuscript. The proofs in this paper are analytic; finite computational checks are supplementary. The authors take full responsibility for the content of this paper.

\section*{Formal verification}
Lean~4 repository:
\begin{center}
\footnotesize
\url{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/simple-interpolation-in-polydisc-hardy-spaces}
\end{center}

\end{document}